\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,needspace}
\usepackage[letterpaper,hmargin=1in,top=.84in,bottom=.82in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{174E83}
\usepackage[colorlinks,allcolors=linkblue,breaklinks=true]{hyperref}
\hypersetup{pdftitle={Krisman's kernel and its square recover every even Dirichlet beta value},pdfauthor={twinheterodox}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}

\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Kappas}{\mathcal K}
\DeclareMathOperator{\Res}{Res}
\title{\LARGE\bfseries Krisman's kernel and its square recover\\
every even Dirichlet beta value}
\author{twinheterodox\\[-1pt]\small Prepared with Codex}
\date{December 13, 2026}

\begin{document}
\maketitle
\begin{abstract}
Krisman used the second derivative of his kernel to eliminate Catalan's
constant \(\beta(2)\) and prove that at least one of the next seventeen
even Dirichlet beta values is irrational~\cite{Krisman}. We later used the
fourth derivative of its square to eliminate \(\beta(4)\) as well~\cite{Powered}.
Goel has since proved that every positive even beta value is
transcendental~\cite{Goel}. Can we recover \(\beta(4)\) or Catalan's constant
from the alternating sums if we start at the original derivative orders
and increase them in steps of two? For the fixed kernel \(R_{480}\) and
its square, we prove that these sums recover \(\beta(4),\beta(6),\ldots\)
by rational arithmetic. Using Goel's theorem,
we show that Catalan's constant remains transcendental over their field.
Adding the undifferentiated sum of either function recovers it.
\end{abstract}

\section{Why revisit the irrationality proofs?}

Our original aim was to prove that \(\beta(4)\) is irrational, where
\(\beta(s)=1-3^{-s}+5^{-s}-\cdots\) is Dirichlet's beta function.
Krisman~\cite[Theorem~1.1]{Krisman} proved that at least one of
\(\beta(4),\beta(6),\ldots,\beta(36)\) is irrational. We used the
square of his kernel to prove the same for
\(\beta(6),\beta(8),\ldots,\beta(74)\)~\cite[Theorem~1]{Powered}.
Goel's recent preprint~\cite[Theorem~1.1]{Goel} proves that all positive
even beta values are algebraically independent. Each is therefore
transcendental, settling the original question.

Krisman deliberately removed Catalan's constant \(G=\beta(2)\) by summing
the second derivative of his rational function \(R_n\) with alternating
signs~\cite[\S\S1.2, 2]{Krisman}. Summing the fourth derivative of \(R_n^2\)
removed \(\beta(4)\) as well~\cite[\S2]{Powered}. What did those two
differentiations discard? At \(n=480\), take those and all higher even
derivatives. We prove that their sums recover every positive even beta value
except \(G\). By Goel's theorem, \(G\) is transcendental over their field.
Adding the undifferentiated sum of either function recovers it by rational
arithmetic (Corollary~\ref{cor:orders}).

For a rational function \(F\) tending to zero at infinity with no pole at a
nonnegative integer, write \(J_k(F)=\sum_{m\ge0}(-1)^mF^{(k)}(m)\)
for the alternating sum of its \(k\)-th derivative, with \(F^{(0)}=F\).
Pairing consecutive terms proves convergence at \(k=0\). All the kernel
sums below converge absolutely. If we start both lists at order zero, the
first 34 sums from \(R_{480}\) and the first 16 from its square already
recover \(\beta(2),\beta(4),\ldots,\beta(100)\).

Take \(n\) to be a positive multiple of \(480=\operatorname{lcm}(6,160)\)
so the endpoint scales below are integers. Put
\(\Kappas=\{1,\ldots,8\}\cup\{10,12,\ldots,46\}\).
The poles are negative half-integers of order at most 35. The denominator
exponents \(B_{n,a}\) and Krisman's kernel in the
normalization of~\cite[\S2]{Powered} are
\begin{equation}\label{eq:kernel}
 \begin{aligned}
 B_{n,a}&=8+\#\{\kappa\in\Kappas:\kappa n/160\le\min(a,n-a)\},
 \qquad 0\le a\le n,\\[3pt]
 R_n(t)&=(2t+n+1)
       \frac{\prod_{\ell=-13n/6-1}^{7n/6}(t-\ell)^3}
            {\prod_{a=0}^{n}(t+a+1/2)^{B_{n,a}}}.
 \end{aligned}
\end{equation}

\begin{theorem}\label{thm:main}
Take \(n=480\), or \(n=480p\) for any sufficiently large prime \(p\).
For every integer \(h\ge0\), the 50 sums
\[
 \begin{array}{ll}
 J_{2h}(R_n),\ J_{2h+2}(R_n),\ \ldots,\ J_{2h+66}(R_n), &\quad (34\text{ sums}),\\
 J_{2h}(R_n^2),\ J_{2h+2}(R_n^2),\ \ldots,\ J_{2h+30}(R_n^2), &\quad (16\text{ sums})
 \end{array}
\]
are an invertible rational affine transformation of
\(\beta(2h+2),\beta(2h+4),\ldots,\beta(2h+100)\).
\end{theorem}

In particular, Catalan's constant is a rational linear combination of 1
and the 50 sums at \(h=0\). Equation~\eqref{eq:catalan} gives the inverse for \(G\).

Rivoal and Zudilin~\cite[\S\S2--3, Lemma~2]{RZ} used hypergeometric series to construct
linear forms in even beta values. The differentiation in Krisman's
construction adapts Rivoal's method for eliminating early odd zeta
values~\cite[\S2, Lemma~1]{Rivoal}. Our arithmetic
supplement~\cite[Theorem~8.1 and \S8.2]{Arithmetic} proved invertibility
for a choice of sixteen polynomial multipliers, recovering
\(1,\beta(2),\beta(4),\ldots,\beta(30)\). Here the two functions are fixed.
What if we discard the square altogether? Using Goel's theorem, we show
that the first sixteen even beta values remain algebraically independent
over the field of all even derivative sums of \(R_n\) alone. Adding the
first sixteen sums from the square recovers all sixteen missing values
(Corollary~\ref{cor:one}).

\section{What an even derivative does to the coefficients}\label{sec:coeffs}

The elementary function \(g(t)=(t+1/2)^{-2}\) gives \(J_0(g)=4G\).
Its successive even derivatives already give one beta value each. Define
\begin{equation}\label{eq:V}
 V_h=J_{2h}(g)=2^{2h+2}(2h+1)!\,\beta(2h+2).
\end{equation}
Other half-integer poles mix these values. For example, \(g(t+1)\) contributes
\(4-4G\) at order zero, because shifting the sum by one discards its first
term and changes its sign. We use this observation to express every kernel
in~\eqref{eq:kernel} as derivatives of \(g\), up to a term whose alternating
sum is rational.

Write \(D=d/dt\). If a rational function \(H\) tends to zero at infinity and
has only negative half-integer poles, then
\begin{equation}\label{eq:tel}
 J_k\bigl(H(t)+H(t+1)\bigr)=H^{(k)}(0).
\end{equation}
Indeed, consecutive terms cancel and the final term tends to zero. Write the
partial fractions of a proper \(F\in\Q(t)\) with such poles as
\[
 F(t)=\sum_{a\ge0,\,i\ge1}\frac{c_{a,i}}{(t+a+1/2)^i},
 \qquad C_i(F)=\sum_{a\ge0}(-1)^a c_{a,i}.
\]
Both sums are finite. Terms from poles an integer apart acquire opposite
signs at each unit shift, which accounts for the sign in \(C_i(F)\).

\begin{lemma}\label{lem:normal}
Suppose \(C_i(F)=0\) for odd \(i\), and put
\begin{equation}\label{eq:poly}
 P_F(X)=\sum_{j\ge1}\frac{C_{2j}(F)}{(2j-1)!}\,X^{j-1}.
\end{equation}
There is a proper \(H_F\in\Q(t)\) with only negative half-integer poles such that
\[
 F(t)=P_F(D^2)g(t)+H_F(t)+H_F(t+1).
\]
Consequently, if \(P_F(X)=\sum_j b_jX^j\), then
\begin{equation}\label{eq:row}
 J_{2h}(F)-H_F^{(2h)}(0)=\sum_j b_j V_{h+j}\qquad(h\ge0).
\end{equation}
\end{lemma}

\begin{proof}
Since \(D^{2j-2}g=(2j-1)!(t+1/2)^{-2j}\), subtracting \(P_F(D^2)g\)
leaves a function with every signed coefficient zero. At a fixed order \(i\)
let \(e_a\) be its coefficient at the pole \(-a-1/2\). Starting with
\(u_{-1}=0\), set \(u_a=e_a-u_{a-1}\). Beyond the final pole we have
\(u_a=(-1)^a\sum_b(-1)^be_b=0\). The fractions with coefficients \(u_a\)
thus form a finite sum, and adding its unit translate gives the
coefficients \(u_a+u_{a-1}=e_a\). Summing over \(i\) constructs \(H_F\).
Equations~\eqref{eq:tel} and~\eqref{eq:V} give~\eqref{eq:row}.
\end{proof}

Thus the coefficients of a kernel form one polynomial. Increasing the derivative
order by two multiplies it by \(X\) when all rows are read
against \(V_0,V_1,\ldots\). To see what is needed for recovery, imagine two
rows giving \(V_0+V_1\) and \(V_0+2V_1\). Twice the first row minus the second
gives \(V_0\). The same combination of the shifted rows gives any \(V_h\).
For longer rows, the corresponding calculation is B\'ezout's identity.

\begin{lemma}\label{lem:inverse}
Let \(F_1,F_2\) satisfy Lemma~\ref{lem:normal}, with coefficient polynomials
\(P,Q\) of positive degrees \(d,e\), respectively. If \(P,Q\) are coprime,
the \(e\) consecutive even derivative sums of \(F_1\) and the \(d\) of \(F_2\)
starting at order \(2h\) give an invertible rational affine transformation
of \(V_h,\ldots,V_{h+d+e-1}\).
\end{lemma}

\begin{proof}
After subtracting the rational terms in~\eqref{eq:row}, the rows are the
coefficient vectors of
\begin{equation}\label{eq:syl}
 P,XP,\ldots,X^{e-1}P,\qquad Q,XQ,\ldots,X^{d-1}Q .
\end{equation}
A relation would give \(UP+WQ=0\) with \(\deg U<e\) and \(\deg W<d\).
Since \(Q\mid UP\) and \(P,Q\) are coprime, \(Q\mid U\). Thus \(U=W=0\).
The \(d+e\) rows form a basis of the polynomials of degree less than \(d+e\).
\end{proof}

In particular there are computable \(U=\sum u_jX^j,\ W=\sum w_jX^j\)
in those degree ranges with \(UP+WQ=1\). Put \(F_1=R_n,\ F_2=R_n^2\).
As soon as we prove coprimality, the promised formula for Catalan's constant is
\begin{equation}\label{eq:catalan}
 4G=\sum_{j=0}^{33}u_j\bigl(J_{2j}(F_1)-H_{F_1}^{(2j)}(0)\bigr)
    +\sum_{j=0}^{15}w_j\bigl(J_{2j}(F_2)-H_{F_2}^{(2j)}(0)\bigr).
\end{equation}
The recurrence in Lemma~\ref{lem:normal} and the polynomial Euclidean algorithm
specify all its rational constants.

\section{A certificate for the kernel and its powers}\label{sec:cert}

To see the symmetry \(R_n(-n-1-t)=R_n(t)\) in~\eqref{eq:kernel},
observe that reflection permutes the integer zeros and pairs the factors at \(a\) and \(n-a\).
Their orders agree, and the factor \(2t+n+1\) supplies the remaining sign.
It follows that the partial fractions of \(R_n^q\) satisfy
\(c_{n-a,i}=(-1)^ic_{a,i}\). Since \(n\) is even, the signed sum \(C_i\)
vanishes at every odd order, including at the central pole. Thus
Lemma~\ref{lem:normal} applies. The largest possible even order is
\(2\lfloor35q/2\rfloor\), giving degree bounds \(16,34,51\) for \(q=1,2,3\).
Each polynomial in~\eqref{eq:syl} contributes as many rows as the degree
of its partner. If the first two degrees are indeed 16 and 34, this explains
the 34 kernel sums and 16 square sums in Theorem~\ref{thm:main}.
We check the cube as well to obtain two further recovery formulas.

It is convenient to do the arithmetic at integer poles. Put \(x=2t+n+1\)
and
\begin{equation}\label{eq:x}
 F_n(x)=
 \frac{x\displaystyle\prod_{\substack{|z|\le 10n/3+1\\ z\ {\rm odd}}}(x-z)^3}
      {\displaystyle\prod_{a=0}^n(x-n+2a)^{B_{n,a}}}.
\end{equation}
Changing variables in~\eqref{eq:kernel} gives \(R_n(t)=u_nF_n(2t+n+1)\)
with \(u_n=2^{179n/10+29}\). Let \(P^x_{q,n}\) be given by~\eqref{eq:poly}
using the coefficients of \((x-n+2a)^{-i}\) in \(F_n^q\), with the same
sign \((-1)^a\). Since \(x-n+2a=2(t+a+1/2)\), we have
\begin{equation}\label{eq:scale}
 P_{R_n^q}(X)=\tfrac14 u_n^q P^x_{q,n}(X/4).
\end{equation}
The change of variable and the scalar preserve degrees and coprimality.

\subsection{Two finite calculations at \texorpdfstring{\(n=480\)}{n = 480}}\label{sec:two}

Write \(N=480\). The odd zeros of \(F_N\) extend to \(\pm1601\).
The proof for \(n=Np\) will use the function obtained by removing
the two outermost triple zeros,
\[
 \widetilde F(x)=F_N(x)\big/\bigl((x-1601)^3(x+1601)^3\bigr).
\]
Its odd zeros extend to \(\pm1599\). We call this smaller function the seed.
For either function form the three coefficient polynomials in the \(x\)
coordinate. The resultant \(\Res(P,Q)\) is the determinant of the Sylvester
matrix of \(P,Q\), formed from their shifted coefficient rows as in~\eqref{eq:syl}.
It is nonzero precisely when the two polynomials are coprime. We use the
usual convention with descending coefficients and the largest shift first.

\begin{center}
\begin{tabular}{lrrrrrr}
\toprule
Function & Prime & \(P_1(0)\) & \(P_2(0)\) & \(\Res(P_1,P_2)\) & \(\Res(P_1,P_3)\) & \(\Res(P_2,P_3)\)\\
\midrule
\(F_N\)             &10007& 351&2099&4016&5228&4022\\
\(\widetilde F\)    &10007&1642&7637&7808&4627&5019\\
\(F_N\)             &10009&2112&1542& 248& 454&9231\\
\(\widetilde F\)    &10009& 367&2563&4002&8794&7130\\
\bottomrule
\end{tabular}
\end{center}

Here \(P_q\) refers to the \(q\)-th power of the function in its row.
The three degrees are \(16,34,51\) in every row. The distinct integer
poles survive reduction at each test prime, and all factorials in
\eqref{eq:poly} are units there. Thus each modular polynomial is the
reduction of the rational one. The nonzero leading coefficients certify
the three degrees over \(\Q\), and the nonzero resultants certify pairwise
coprimality over \(\Q\). The two nonzero constant terms will tell us what
an undifferentiated sum contributes (Corollary~\ref{cor:orders}).
Equation~\eqref{eq:scale} carries all three conclusions back to \(R_{480}\)
and its powers. Section~\ref{sec:verification} gives the verification code.

\subsection{Why the seed works at every sufficiently large prime}\label{sec:lift}

When \(n=Np\), a direct calculation has \(480p+1\) poles. Call \(a\) the
address of the pole \(Np-2a\). As in the earlier prime-dilation
argument~\cite[Lemmas~4 and~5]{Powered}, each of the 35 denominator blocks
has one more address divisible by \(p\) than it has in any other residue
class. The numerator factor \(x\) costs one of those 35 powers of \(p\).
The remaining advantage of at least 34 powers will let us discard every
other class when we reduce the coefficient polynomial modulo \(p\).

Use an odd prime \(p>2081\). In \(F_{Np}(pu)\), the denominator factors
divisible by \(p\) correspond to \(a=pb\), with \(0\le b\le N\),
and their orders are \(B_{N,b}\). Summing the block lengths gives
\(8(481)+\sum_{\kappa\in\Kappas}(481-6\kappa)=13427\). The odd numerator
roots divisible by \(p\) are \(pv\) with \(v\) odd and
\(|pv|\le1600p+1\). Dividing by \(p\) leaves \(|v|\le1599\).
There are 1600 such roots, each triple. Counting also the numerator
factor \(pu\) gives the exponent \(1+3\cdot1600-13427=-8626\).
After extracting this power, every other factor reduces to a nonzero
constant. Hence, for some \(\lambda_p\in\F_p^\times\),
\[
 p^{8626}F_{Np}(pu)\equiv\lambda_p\widetilde F(u)\pmod p.
\]
After removing the pole at \(u=N-2b\), all remaining denominators have
unit constant term there. The other seed pole differences have absolute
value at most \(960<p\). We may therefore reduce each coefficient in the
Laurent expansion. In the \(q\)-th power, a term \(c_{pb,i}(x-Np+2pb)^{-i}\)
is multiplied by \(p^{8626q-i}\). The resulting coefficient reduces to
\(\lambda_p^q\widetilde c_{b,i}\), where tildes denote seed coefficients.

For an address \(a\) with \(p\nmid a\), write \(\xi=Np-2a\) and substitute
\(x=\xi+pz\). Each denominator block has endpoints at multiples of \(p\)
in the address variable. A block of width \(wp\) therefore contains \(w\)
addresses in each nonzero residue class. Adding the widths with their
multiplicities gives \(13392=13427-35\) denominator factors congruent to
\(x-\xi\) modulo \(p\). Among the odd integers from \(-1600p+1\) to
\(1600p-1\), every residue occurs 1600 times. Thus at least 4800 numerator
factors also supply \(p\). After removing the pole at \(z=0\), the remaining
denominators are units there, since a nonzero pole difference divisible by
\(p\) has absolute value at most \(960p<p^2\). It follows that
\(p^{8592q-i}c_{a,i}\) is integral at \(p\), where \(8592=13392-4800\).
The multiplier \(p^{8626q-i}\) consequently makes every such coefficient
zero modulo \(p\).

Let \(\widetilde P_q\) denote the seed polynomial. For \(i=2j\), the
coefficient in~\eqref{eq:poly} is divided by \((2j-1)!\), a unit at \(p\).
Also \((-1)^{pb}=(-1)^b\). Collecting the two kinds of addresses gives the
coefficientwise congruence
\begin{equation}\label{eq:lift}
 p^{8626q-2}P^x_{q,Np}(X/p^2)
       \equiv \lambda_p^q\widetilde P_q(X)\pmod p .
\end{equation}
For the seed, the three leading coefficients, the three pairwise resultants
and the constant terms \(\widetilde P_1(0),\widetilde P_2(0)\) are all
nonzero rational numbers by Section~\ref{sec:two}. Exclude the finitely many
primes dividing a numerator or denominator of any of them. At every
remaining \(p>2081\), \eqref{eq:lift} preserves all three degrees and
pairwise coprimality. Taking \(X=0\) also preserves the two nonzero constant
terms. The rescalings of \(X\) and~\eqref{eq:scale} carry these conclusions
back to \(R_{Np}\) and its powers over \(\Q\).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For each indicated \(n\), Sections~\ref{sec:two} and~\ref{sec:lift} give
coprime polynomials for \(R_n,R_n^2\) of degrees \(16,34\).
Lemma~\ref{lem:inverse} now recovers \(V_h,\ldots,V_{h+49}\) from the
34 and 16 indicated sums. Dividing each \(V_j\) by its rational factor
in~\eqref{eq:V} gives exactly the stated beta values. At \(h=0\) the row
for the constant polynomial 1 gives~\eqref{eq:catalan}.
\end{proof}

The same proof with \(R_n,R_n^3\) gives a block of \(16+51=67\) values,
from \(\beta(2)\) through \(\beta(134)\) at \(h=0\).
With \(R_n^2,R_n^3\) the block has \(34+51=85\) values, through \(\beta(170)\).
Using these inverses for rational approximation would require estimates for the sizes of their coefficients.

\Needspace{10\baselineskip}
\subsection{Starting at the original derivative orders}\label{sec:orders}

Krisman's second derivative and our fourth derivative of the square both
skip the coordinate \(V_0=4G\). The square also skips \(V_1=96\beta(4)\).
Together, how much can their higher derivatives recover?

\begin{corollary}\label{cor:orders}
Let \(n\) be as in Theorem~\ref{thm:main}. The even derivative sums starting
at order two for \(R_n\) and four for \(R_n^2\) together generate
\(\Q(\beta(4),\beta(6),\ldots)\) over \(\Q\). By Goel's theorem, \(G\)
is transcendental over this field.
The first 35 sums from the kernel and the first 16 from its square
recover \(\beta(4),\beta(6),\ldots,\beta(104)\) by rational arithmetic.
Adding either \(J_0(R_n)\) or \(J_0(R_n^2)\) to those 51 sums recovers \(G\).
\end{corollary}

\begin{proof}
Write \(P=P_{R_n}\) and \(Q=P_{R_n^2}\). By~\eqref{eq:row} the two
starting rows are \(XP\) and \(X^2Q\). Each further pair of differentiations
multiplies its row by \(X\). Since \(P,Q\) are coprime and \(P(0)\ne0\),
\(P\) is also coprime to \(XQ\). Thus the rational span of the allowed rows is
\[
 (XP,X^2Q)=X(P,XQ)=(X).
\]
Every row has zero \(V_0\) coefficient, and the span contains the row \(X^j\)
for each \(V_j\) with \(j\ge1\). Since the endpoint terms in~\eqref{eq:row}
are rational, this proves the field equality. Goel's joint algebraic
independence of the even beta values then shows that \(G\) is transcendental
over this field.

In the coordinates \(V_1,V_2,\ldots\), the two starting rows are \(P,XQ\),
of degrees 16 and 35. The basis argument of Lemma~\ref{lem:inverse} gives
an invertible system for \(V_1,\ldots,V_{51}\) using the 35 shifts of \(P\)
from orders 2 through 70 and the 16 shifts of \(XQ\) from orders 4 through
34. Finally, for \(F=R_n\) or \(R_n^2\), equation~\eqref{eq:row} at \(h=0\)
has coefficient \(P_F(0)\ne0\) on \(V_0=4G\). The other values that occur
are among \(V_1,\ldots,V_{34}\), already recovered. Solving this one
equation gives \(G\).
\end{proof}

\section{What one kernel determines}\label{sec:one}

Throughout this section take \(n=480\) or \(n=480p\) for a sufficiently
large prime \(p\), as in Theorem~\ref{thm:main}. How much information is
lost if we keep every even derivative of \(R_n\)
but discard its square? The polynomial in Lemma~\ref{lem:normal} gives a
precise answer. For a family of proper rational functions satisfying that
lemma, all their even derivatives give the coefficient polynomials
\(X^jP_F(X)\), \(j\ge0\). Their rational linear span is the ideal generated
by the \(P_F\). If at least one is nonzero, this ideal consists of the
multiples of their monic greatest common divisor \(P_*\).
Polynomial division shows that adjoining the first \(d=\deg P_*\) values
\(V_0,\ldots,V_{d-1}\) suffices to recover the entire sequence. This assertion
uses rational identities alone.

For \(R_n\) alone, \(P_{R_n}\) has degree 16, so no combination of its
shifts gives the constant polynomial \(1\), the row for \(V_0=4G\).
Could \(G\) nevertheless satisfy a polynomial equation over the field of
these sums? Goel's Theorem~1.1 gives joint algebraic independence over
\(\overline{\Q}\) of \(\pi,\log 2\), the odd zeta values
\(\zeta(3),\zeta(5),\ldots\), and the even beta values
\(\beta(2),\beta(4),\ldots\)~\cite{Goel}. Our earlier paper
also gives this family from the period and comparison inputs stated
there~\cite[Theorem~1]{Endpoints}. In particular, the \(V_j\) are
algebraically independent over
\[
 K=\overline{\Q}\bigl(\pi,\log 2,\zeta(3),\zeta(5),\ldots\bigr).
\]
Thus \(G\) in Corollary~\ref{cor:orders} remains transcendental even
after adjoining \(K\). More generally, different basis elements of \(K[X]\), read as
coefficient rows against the \(V_j\), give algebraically independent
numbers. Indeed, any finite set of independent rows can be extended to
a basis in a finite number of coordinates, and an invertible linear change
of variables preserves algebraic independence.

\Needspace{7\baselineskip}
\begin{corollary}\label{cor:one}
Using Goel's independence theorem, for every \(n\) in Theorem~\ref{thm:main}
the 50 sums in that theorem are
algebraically independent over \(K\). The infinite sequence
\(J_0(R_n),J_2(R_n),\ldots\) is also algebraically independent over \(K\).
Over the field generated by this sequence and \(K\), the first sixteen
values \(G=\beta(2),\beta(4),\ldots,\beta(32)\) are algebraically independent.
Adjoining them generates the field of all even beta values over \(K\), as does
adjoining the first sixteen even derivative sums of \(R_n^2\).
\end{corollary}
\begin{proof}
The finite assertion follows from Theorem~\ref{thm:main}. For the infinite
one, the shifts \(X^jP_{R_n}\) form a basis of the ideal \((P_{R_n})\).
The quotient \(K[X]/(P_{R_n})\) has dimension 16. The classes of
\(1,X,\ldots,X^{15}\) form a basis, and multiplication by \(P_{R_n^2}\)
is invertible in the quotient by coprimality. Thus
\(X^jP_{R_n^2}\), \(0\le j<16\), complement the first basis. Reading these
polynomials as in~\eqref{eq:row} proves the assertions, including generation
of the full field.
\end{proof}

The odd derivatives behave differently. At order \(2h+1\) the surviving
\(C_{2j}(R_n^q)\) multiply odd beta values \(\beta(2j+2h+1)\).
Euler's evaluations~\cite[\S1]{RZ} make the result a polynomial in \(\pi\)
over \(\Q\), including its rational endpoint term. Its highest power has
nonzero coefficient by Section~\ref{sec:cert}, so for \(q=1,2,3\) each
odd derivative sum is transcendental by the transcendence of \(\pi\) alone.

\Needspace{6\baselineskip}
\subsection{The telescoping criterion}

There is a related distinction between a value of an alternating sum and
the function obtained by moving its starting point. Let \(F\) be proper
over \(\overline{\Q}\), with poles at negative integers or negative
half-integers. In each of the two classes, indexed by \(u=1,1/2\), let
\(C_{u,i}=\sum_{a\ge0}(-1)^a c_{u,a,i}\), where \(c_{u,a,i}\) multiplies
\((t+u+a)^{-i}\). The recurrence in Lemma~\ref{lem:normal}, applied in each
class, shows that \(F=H(t)+H(t+1)\) with proper rational \(H\) exactly when
all \(C_{u,i}\) vanish. This is the alternating version of the discrete
residue test for rational summation~\cite[Proposition~2.5]{ChenSinger}.

\paragraph{Algebraic values.}
One algebraic value \(J_k(F)\) already forces this rational telescoping
identity. Here we use the full joint independence in Goel's theorem.
For example, \(J_0\bigl((t+1)^{-3}+(t+1)^{-5}\bigr)\) is a linear
combination of \(\zeta(3)\) and \(\zeta(5)\), so we also need to exclude
cancellations among the generators of \(K\).
For \(s=i+k\), shifting the initial segment in the partial fractions gives,
apart from algebraic endpoints, the contribution
\[
 (-1)^k(i)_k\bigl(2^s C_{1/2,i}\beta(s)+C_{1,i}\eta(s)\bigr),
 \qquad \eta(s)=\sum_{m\ge1}(-1)^{m-1}m^{-s},
\]
where \((i)_k=i(i+1)\cdots(i+k-1)\) and \((i)_0=1\).
At even \(s\), the two values are an independent beta value and a nonzero
rational multiple of \(\pi^s\). At odd \(s\) they are a nonzero rational
multiple of \(\pi^s\) and either \(\log2\) or a nonzero rational multiple of
\(\zeta(s)\). At \(s=1\) the shift is justified by taking finite partial
sums first. Thus every nonconstant monomial has a distinct source.
Algebraicity forces every \(C_{u,i}\) to vanish, and~\eqref{eq:tel}
then gives \(J_k(F)=H^{(k)}(0)\) at \emph{every} order. Earlier numerical
dichotomies for alternating sums with simple rational poles are due to
Adhikari, Saradha, Shorey and Tijdeman~\cite[Corollary~4.1]{Adhikari},
with explicit tests in certain low degrees by Saradha and Tijdeman~\cite[\S3]{Saradha}.

\paragraph{Differential transcendence.}
Let the starting point vary in \(G_F(z)=\sum_{m\ge0}(-1)^mF(z+m)\).
Then \(G_F^{(k)}(0)=J_k(F)\). We can decide whether \(G_F\) satisfies an algebraic differential
equation over \(\C(z)\) without any independence input. Pairing consecutive
terms gives normal convergence away from the poles and a meromorphic
continuation across their isolated locations. Write \(\sigma f(z)=f(z+1)\).
Adding the shifted series cancels every term after the first, giving
\[
 (1+\sigma)G_F=F,\qquad (\sigma^2-1)G_F=(\sigma-1)F.
\]
If \(G_F\) satisfies an algebraic differential equation over \(\C(z)\),
Hardouin and Singer~\cite[Corollary~3.2]{HardouinSinger}, applied with shift
two, give a nonzero constant-coefficient linear differential operator \(L\)
and a rational \(h\) with \(L(\sigma-1)F=(\sigma^2-1)h\).
Consequently \(LF-(1+\sigma)h\) is rational and periodic, hence constant.
Absorb the constant into \(h\). Suppose a pole class has a nonzero signed
coefficient and let \(i\) be its largest such order. If \(L\) has order
\(d\) and leading coefficient \(c\), the signed coefficient of \(LF\) at
order \(i+d\) in that class is \(c(-1)^d(i)_dC_{u,i}\ne0\).
This contradicts \(LF=(1+\sigma)h\). Thus a non-telescoping \(F\)
gives a differentially transcendental function, while telescoping gives
\(G_F=H\). In particular, \(G_{R_n}\) and \(G_{R_n^2}\) are both
differentially transcendental for every \(n\) in Theorem~\ref{thm:main}.

\Needspace{8\baselineskip}
\section{Verification}\label{sec:verification}

The certificate uses finite-field arithmetic directly on~\eqref{eq:x}.
For each test prime \(\ell\), each odd-zero bound \(1601,1599\), and each pole
\(\xi=N-2a\), write the function near \(\xi\) as \(z^{-b}U(z)\), where
\(z=x-\xi\), \(b\) is the actual pole order and \(U(0)\ne0\).
At \(\xi=0\) the numerator factor \(x\) lowers \(b\) by one.
For every remaining root or pole \(\gamma\ne\xi\), let \(e_\gamma\)
be its signed multiplicity (positive for a zero). Then
\[
 L_k=(-1)^{k-1}\sum_{\gamma\ne\xi}\frac{e_\gamma}{(\xi-\gamma)^k}
     =[z^{k-1}]\,U'(z)/U(z).
\]
Starting with \(w_0=U(0)^q\), compute the coefficients of \(U^q\) from
\(j w_j=q\sum_{k=1}^j L_kw_{j-k}\) through \(j=qb-1\).
The coefficient at pole order \(i\) is \(w_{qb-i}\). Summing with signs
\((-1)^a\) and dividing as in~\eqref{eq:poly} gives the polynomials
and their constant terms. Their three pairwise Sylvester determinants
complete the table in Section~\ref{sec:two}. All divisions use
units at the two test primes. As a check on the local expansions, the program
also reconstructs each rational function at the ordinary point \(x=5000\).

From the \texttt{recovering-even-beta-values} directory in the source
package~\cite{Repository}, run \texttt{python3 checks/verify.py}.
The program uses the Python standard library. A second implementation,
\texttt{checks/check\_by\_products.py}, builds the numerator and denominator
as full polynomials, translates them to each pole and divides their power
series. Using \texttt{python-flint}, it reproduces the constant terms and
all twelve pairwise resultants. The two programs also check the 51-row
system of Corollary~\ref{cor:orders}. The first computes \(\Res(P_1,XP_2)\)
directly and the second checks a B\'ezout identity for this pair as well
as the three original pairs.
For the trimmed seed, the earlier
\href{https://github.com/twinheterodox/dirichlet-series/tree/main/powered-beta-kernels/checks}{coefficient tables and their checkers}
also give the coefficient of \(X^{j-1}\) by dividing their entry at
\(s=2j+2q\) by \((s-1)!\).

A separate AI model audited the mathematics and exposition of the seven-page
December 13 draft. It confirmed the prime-dilation proof, inverted the
systems of sizes 50, 67, 85 and 51 at three primes, and checked the use of
Goel's theorem, taking its underlying period and motivic results as given.

\end{document}